\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Bruhat intervals that disprove Reading's cd-index conjecture}]{hyperref}
\input glyphtounicode
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Bruhat intervals that disprove Reading's cd-index conjecture}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 12, 2026}

\begin{document}
\maketitle

\begin{abstract}
The cd-index encodes the numbers of chains through specified ranks of a
Bruhat interval. In 2004 Nathan Reading conjectured that the cd-indices
of dual stacked polytopes give coefficientwise upper bounds and showed
that Bruhat intervals realize the proposed bounds. For intervals
starting at the identity, the bound follows from Reading's Theorem~7.4
together with Karu's later nonnegativity theorem. We give a counterexample with endpoints of
lengths four and ten in the universal Coxeter group on three generators.
One coefficient is 28, while the corresponding coefficient in Reading's
six-generator comparison interval is 25. In every degree $n\ge5$
(intervals of rank $n+1$), we give a family for which the excess grows
quadratically with the length of the lower endpoint. For the
degree-five example, Lean checks the rank sizes of both intervals and
the identity expressing the coefficient through their two highest
proper ranks.

This work has not yet been reviewed by experts. The proofs, computations,
Lean formalization, code and text were produced by AI models from OpenAI
and Anthropic, working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}

A bounded graded poset is \emph{Eulerian} if every interval of positive
rank has equally many elements of even and odd relative rank. Bruhat
intervals are Eulerian \cite[Corollary~2.7.10]{bb}. Their flag numbers
count chains through specified sets of proper ranks. The cd-index
$\Phi_P$ packages these counts in two noncommuting variables $c$ and $d$
with weights one and two, respectively. For a poset $P$ of rank $n+1$,
$\Phi_P$ is homogeneous of degree $n$. Section~\ref{sec:coefficient}
gives the formula relating it to the flag numbers. For a cd-word $w$,
write $[w]\Phi_P$ for its coefficient.

Let $\ell$ denote Coxeter length, and let $[u,v]$ be the interval in
strong Bruhat order. A dual stacked polytope is the polar dual of a
polytope obtained by starting with a simplex and stacking simplices
successively on facets. Reading's Conjecture~7.3 \cite{reading}, in a
fixed Coxeter system, states
\begin{quote}
The coefficientwise maximum of all cd-indices $\Phi_{[u,v]}$ with
$\ell(u)=k$ and $\ell(v)=d+k+1$ is attained on a Bruhat interval which
is isomorphic to a dual stacked polytope of dimension $d$ with $d+k+1$
facets.
\end{quote}
Reading's dimension $d$ is our $n$. Bayer's survey
\cite[Conjecture~5.2]{bayer} states the bound as follows.
\begin{quote}
Let $(W,S)$ be a Coxeter system, and let $[u,v]$ be an interval in the
Bruhat order of $W$ with $u$ of length $k$ and $v$ of length $n+k+1$.
Then the cd-index of $[u,v]$ is coefficientwise less than or equal to
the cd-index of a dual stacked $n$-polytope with $n+k+1$ facets.
\end{quote}

All dual stacked $n$-polytopes with the same number of facets have
the same cd-index. In their simplicial polars, each stacking changes
the face numbers by fixed amounts. For each rank set, the maximum
proper face of a chain determines a Boolean interval in which to count
the rest of the chain. Thus the face numbers determine the flag numbers,
and duality reverses the ranks.

For an integer $m\ge3$, let $W_m$ be the universal Coxeter group on
$s_0,\ldots,s_{m-1}$, with relations $s_i^2=1$. Write $C_j^{(m)}$
for the prefix of length $j$ of the periodic word $s_1s_2\cdots
s_{m-1}s_0s_1\cdots$. In particular, $C_4^{(3)}=s_1s_2s_0s_1$.
Reading's Proposition~7.2 realizes the proposed bound as
$[C_k^{(n+1)},C_{n+k+1}^{(n+1)}]$ in $W_{n+1}$. Reading's Theorem~7.4
and Karu's nonnegativity theorem for Gorenstein* posets
\cite[Theorem~1.3]{karu} establish the bound for intervals starting
at the identity, where $k=0$. Bruhat intervals are Gorenstein*
because they are shellable and Eulerian \cite[Section~6]{billera}.

\begin{theorem}\label{thm:main}
Let $n\ge 5$ and $k\ge 0$ be integers and put $N=n+k+1$. Let
$I=[C_k^{(3)},C_N^{(3)}]$ in $W_3$, and let $Q$ be the face lattice of
a dual stacked $n$-polytope with $N$ facets. Then
\[
 [c^{n-3}dc]\Phi_I-[c^{n-3}dc]\Phi_Q=\binom{k}{2}-n+2.
\]
In particular, Reading's Conjecture~7.3 fails for every $n\ge5$ and
every $k$ with $\binom{k}{2}>n-2$.
\end{theorem}

The endpoints of $I$ have lengths $k$ and $N$, so Bayer's bound
would give $[w]\Phi_I\le[w]\Phi_Q$ for every cd-word $w$. To see why
the theorem also refutes Reading's maximum in a fixed group, embed
$W_3$ in $W_{n+1}$ as the standard parabolic subgroup on
$s_0,s_1,s_2$. Lengths are unchanged, and the subword property gives
the same interval $I$ in the larger group. Thus $I$ and Reading's
comparison interval both lie in $W_{n+1}$. Whenever
$\binom{k}{2}>n-2$, the coefficient of $c^{n-3}dc$ in $I$ exceeds the
common value for all dual stacked $n$-polytopes with $N$ facets. An
interval isomorphic to such a face lattice therefore cannot attain
the coefficientwise maximum in $W_{n+1}$.

For $n=5$ and $k=4$, the proof of Theorem~\ref{thm:main} gives
$28=38-10$ for $I$ and $25=35-10$ for $Q$ (Appendix~\ref{app:checks}).
Lean checks both rank vectors and the degree-five coefficient
identity (Section~\ref{sec:checks}). This construction leaves the
bound in degrees three and four unresolved, as well as the
coefficientwise bounds for other cd-words in degrees at least five.

Billera and Brenti \cite[Corollary~2.3 and Proposition~2.5]{billera}
obtain the ordinary cd-index as the top-degree part of a complete
cd-index that also counts shorter directed Bruhat paths. Ehrenborg
and Readdy \cite[Theorem~6.2]{ehrenborg} give another proof of that
identification, and Blanco \cite[Section~3.3]{blanco} studies the
complete index for universal Coxeter groups.

\section{Proof overview}

The coefficient of $c^{n-3}dc$ is the number of elements of rank
$n-1$ minus the number of rank $n$ (Lemma~\ref{lem:coefficient}).
We obtain these ranks for $I$ by deleting one or two letters from
the upper word. The counting step is to show that distinct deletion
patterns giving reduced words yield distinct elements, and that
each still contains the lower word. For the dual stacked polytope,
the same coefficient is the number of edges of its polar minus the
number of vertices.

\section{The two-rank coefficient}\label{sec:coefficient}

In a graded poset of rank $n+1$ with a minimum and maximum, write
$f_S$ for the number of chains with ranks exactly $S\subseteq\{1,\ldots,n\}$,
so $f_\varnothing=1$. The flag $h$-number $h_S$ is
$\sum_{T\subseteq S}(-1)^{|S\setminus T|}f_T$.
The $ab$-index has coefficient $h_S$ at the word of length $n$ with
$b$ in the positions of $S$ and $a$ elsewhere. For an Eulerian poset $P$, the cd-index $\Phi_P$ is the unique
polynomial in $c=a+b$ and $d=ab+ba$ equal to the $ab$-index, by
Bayer and Klapper's cd-expansion theorem \cite{bk}; see also
\cite[Theorem~2.7]{bayer}. Write $f_i=f_{\{i\}}$ for the size of rank $i$.

\begin{lemma}\label{lem:coefficient}
For an Eulerian poset $P$ of rank $n+1$, with $n\ge3$, the coefficient
$[c^{n-3}dc]\Phi_P$ is $f_{n-1}-f_n$.
\end{lemma}

\begin{proof}
Only a cd-word with at most one $d$ can contribute to an $ab$-word
with a single $b$. The $d$, if present, must cover the position of the
$b$. Both $a^{n-1}b$ and $a^{n-2}ba$ occur once in $c^n$ and once
in $c^{n-2}d$. The latter $ab$-word occurs once more in $c^{n-3}dc$,
and there are no further contributions. Subtracting the two
coefficients gives $[c^{n-3}dc]\Phi_P=h_{\{n-1\}}-h_{\{n\}}$.
The singleton flag $h$-numbers are $f_{n-1}-1$ and $f_n-1$.
\end{proof}

\section{Counting the two ranks}

In $W_m$, the reduced words are exactly the words with no equal
adjacent letters, and each element has a unique reduced word
\cite[Theorem~3.3.1]{bb}; see also \cite[Section~7]{reading}.
By the subword property
\cite[Theorem~2.2.2]{bb}, the rank-$i$ elements of $I$ are the reduced
words of length $k+i$ that occur as subwords of $C_N^{(3)}$ and
contain $C_k^{(3)}$ as a subword. Here subwords are obtained by
deleting positions, which need not be consecutive.

\begin{lemma}\label{lem:ranks}
With $I$, $N$ and $n$ as in Theorem~\ref{thm:main}, the rank sizes of
$I$ at ranks $n$ and $n-1$ are $N$ and $\binom{N}{2}-(N-3)$, respectively.
\end{lemma}

\begin{proof}
Put $v=C_N^{(3)}$. Positions in $v$ have the same letter exactly
when they are congruent modulo three.

\emph{Reduced words.}
After a single deletion any new adjacency joins positions at
distance two, so the resulting word is reduced. The same holds
for two nonconsecutive deletions. A consecutive pair of deletions
in the interior creates an adjacency across distance three and
therefore equal letters. A consecutive pair at an end creates
no new adjacency. The excluded pairs are exactly
$\{j,j+1\}$ with $2\le j\le N-2$, giving $N-3$ pairs.

\emph{Distinct words.}
After at most two deletions the first retained position is in
$\{1,2,3\}$, so its letter determines that position. In a reduced
surviving word, successive retained positions are at distance one
or two. Distance three would repeat the letter. Each successive
pair of letters determines which of the two distances occurs.
Thus the surviving word determines all retained positions.

\emph{The lower endpoint.}
Containment is automatic when $k=0$. For $k>0$, match the letters
of $C_k^{(3)}$ greedily in the surviving word. The candidate position
in $v$ for the $r$th letter is $r+3t$, where $t$ is the number of
failed candidates so far. If the candidate has been deleted, advance
three positions and try the same letter again. If it survives, advance
one position and try the next letter of the prefix. Each failure
accounts for a distinct deleted position. With one deletion the last
candidate is at most $k+3\le N$, and with two it is at most
$k+6\le N$. This last inequality is the only step in the count that
requires $n\ge5$. Every reduced surviving word
therefore contains the lower endpoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:coefficient} and~\ref{lem:ranks},
$[c^{n-3}dc]\Phi_I=\binom{N}{2}-(N-3)-N=\binom{N-2}{2}$.
The $N$ facets of $Q$ correspond to vertices in the stacked
polytope, and its ridges correspond to edges. The starting simplex
has $\binom{n+1}{2}$ edges, and each of the $N-n-1$ stackings
adds $n$ edges. Consequently
$[c^{n-3}dc]\Phi_Q=(n-1)N-\binom{n+1}{2}$.
Subtracting and using $N=n+k+1$ gives the displayed formula
in the theorem.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

For $n=5$ and $k=4$, Lean checks the two rank vectors. The theorems
\texttt{ReadingCd.claimInterval3} and \texttt{ReadingCd.claimInterval6}
state that the endpoints have lengths four and ten, that the lower
endpoint precedes the upper, and that the numbers of elements of lengths
four through ten are the corresponding rows of the table in
Appendix~\ref{app:checks}. The code uses Mathlib's Coxeter systems
and length function. It defines Bruhat order as the reflexive transitive
closure of right multiplication by a reflection that increases length.
Each group element is represented by its unique reduced word. The
proof enumerates reduced subwords of the upper endpoint that contain
the lower word, and proves the subword criterion using chains of
single-letter deletions through reduced words.

The theorem \texttt{ReadingCd.claimBridge} states that, for arbitrary
integer coefficients of a homogeneous degree-five cd-polynomial, the
coefficient of $c^2dc$ equals the coefficient of $aaaba$ minus that of
$aaaab$ after expansion. The two rank theorems use propositional
extensionality, classical choice and quotient soundness. The coefficient
theorem uses propositional extensionality. The
\href{https://github.com/6/clank-lab/tree/reading-cd-index-conjecture-7-3-v1/results/reading-cd-index-conjecture-7-3}{archived result} contains the Lean project in
\texttt{lean/}. The project checks these axiom lists and gives build commands. It pins Lean
v4.34.0 \cite{lean} and Mathlib \cite{mathlib} at revision
\nolinkurl{5ed2965256430c3649e86755f9576b54eca72435}.

The written proof combines these checks with the flag interpretation of
the cd-index and Reading's identification of the six-generator interval
with the face lattice of a dual stacked polytope. It proves the formula
for the general family.

\begin{appendices}
\section{Rank vectors and cd-indices in degree five}\label{app:checks}

The cyclic word on six generators used for the comparison has upper
endpoint $s_1s_2s_3s_4s_5s_0s_1s_2s_3s_4$ and lower endpoint
$s_1s_2s_3s_4$. Both intervals have rank six. The two highest proper ranks already
give the inequality.

\begin{center}
\begin{tabular}{lrrrrrrr}
\hline
Interval and rank & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\hline
Three generators & 1 & 7 & 28 & 51 & 38 & 10 & 1\\
Six generators & 1 & 22 & 55 & 60 & 35 & 10 & 1\\
\hline
\end{tabular}
\end{center}

The full degree-five cd-indices are below. To compute a row, enumerate the
subwords between the endpoints, count chains at each rank set $S$, and
equate coefficients of the $ab$-index and the expanded cd-index as in
Section~\ref{sec:coefficient}. In this example, $c^2dc$ is the only
coefficient that exceeds the bound.

\begin{center}
\begin{tabular}{lrrrrrrrr}
\hline
Interval and cd-word & $c^5$ & $c^3d$ & $c^2dc$ & $cdc^2$ & $cd^2$ &
$dc^3$ & $dcd$ & $d^2c$ \\
\hline
Three generators & 1 & 8 & 28 & 21 & 42 & 5 & 40 & 35 \\
Six generators & 1 & 8 & 25 & 33 & 44 & 20 & 50 & 60 \\
\hline
\end{tabular}
\end{center}
\end{appendices}

\end{document}